\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,hmargin=1.02in,top=.87in,bottom=.92in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{174E83}
\usepackage[colorlinks,allcolors=linkblue,breaklinks=true]{hyperref}
\hypersetup{pdftitle={Even Dirichlet beta values and odd zeta values from paths between -1 and i},pdfauthor={twinheterodox}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\qb}{\overline{\Q}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\trdeg}{trdeg}
\newcommand{\oai}[2]{\href{https://github.com/openai/math/blob/main/preprints/#1-December-11-2026/paper.pdf}{\emph{#2}}}
\title{\LARGE\bfseries Even Dirichlet beta values and odd zeta values\\[2pt] from paths between \(\boldsymbol{-1}\) and \(\boldsymbol{i}\)}
\author{twinheterodox\\[-1pt]\small Prepared with Codex}
\date{December 13, 2026}

\begin{document}
\maketitle
\begin{abstract}
Goel used his general theorem on periods of mixed Tate motives to prove
the joint algebraic independence of \(\pi\), \(\log 2\), the even Dirichlet
beta values \(\beta(2),\beta(4),\ldots\) and the odd zeta values
\(\zeta(3),\zeta(5),\ldots\). We give a different proof for this family
using paths from \(-1\) to \(i\), OpenAI's period orbit bound and the
comparison results stated below. With OpenAI's approximation theorem
for curve periods, we also prove that every nonconstant rational function
of these numbers with real algebraic coefficients has irrationality
exponent two. For Catalan's constant we obtain this exponent without
the period orbit bound.
\end{abstract}

\section{Two values in one difference}

Goel~\cite[Theorem~1.1]{GoelL} proved that \(\pi\), \(\log 2\), the even Dirichlet beta values and the
odd zeta values are jointly algebraically independent. Our aim is to give
a different proof in which every value comes from paths between just
two ordinary points, \(-1\) and \(i\).

Why these endpoints? Consider Catalan's constant \(G=\beta(2)=1-1/3^2+1/5^2-\cdots\)
and Ap\'ery's constant \(\zeta(3)=1+1/2^3+1/3^3+\cdots\).
Write \(\Li_k(z)=\sum_{n\ge1}z^n/n^k\) for the polylogarithm.
The difference \(D_k=\Li_k(i)-\Li_k(-1)\) gives us both constants.
\[
 D_2=\frac{\pi^2}{16}+iG,\qquad
 D_3=\frac{21}{32}\zeta(3)+i\frac{\pi^3}{32}.
\]
Here \(\beta(k)=\sum_{n\ge0}(-1)^n/(2n+1)^k\) and
\(\zeta(k)=\sum_{n\ge1}n^{-k}\) for integers \(k\ge2\).
The pattern continues. At even indices the imaginary part of \(D_k\)
is \(\beta(k)\). At odd indices the real part is a nonzero rational multiple of
\(\zeta(k)\). In each case the other part is a rational multiple of \(\pi^k\).

\begin{theorem}[Special case of Goel's Theorem~1.1]\label{thm:main}
Assuming the inputs of Section~\ref{sec:inputs}, the numbers
\[
 \pi,\quad \log 2,\quad \beta(2),\quad\zeta(3),\quad
 \beta(4),\quad\zeta(5),\quad\beta(6),\quad\ldots
\]
are algebraically independent over \(\qb\).
\end{theorem}

Thus no polynomial relation with algebraic coefficients connects
any finite list of distinct entries. Goel's theorem covers all prime logarithms and noncritical primitive
Dirichlet \(L\)-values. He deduces it from his theorem on periods of mixed
Tate motives over number fields~\cite[Theorem~1.1 and Corollary~1.3]{Goel}.
We retain his comparison results. The explicit paths from \(-1\) to \(i\)
let us bypass his general theorem on generators~\cite[Theorem~1.2]{Goel}.

We first express \(D_k\) as a rational combination of integrals.
The difficulty is to isolate \(D_k\) in a two-dimensional space on
which Galois acts. Already for \(G\), a length-one integral we want
to discard can contribute to the length-two integral we need.

Section~\ref{sec:mu} compares rational approximations to \(G\) and to
\(G/\zeta(3)\). Both have irrationality exponent two under the stated
hypotheses. Only the second deduction uses Theorem~\ref{thm:main}.

\section{Removing the winding terms}\label{sec:paths}

Work on the complex line with \(0\) and \(1\) removed. Put
\[
 a=\frac{dz}{z},\qquad b=\frac{dz}{1-z},\qquad T=2\pi i .
\]
For \(m\in\Z\), let \(\gamma_m\) run from \(-1\) to \(-1/2\) along the real axis,
turn through angle \(2\pi(m-1/4)\) on the circle of radius \(1/2\),
then run from \(i/2\) to \(i\) along the imaginary axis. Thus
\(\Delta_m=\int_{\gamma_m}a=T(m-1/4)\).
The first path \(\gamma_0\) turns clockwise by a quarter turn.
The path \(\gamma_1\) goes the other way by three quarters of a turn.

For a word in \(a,b\) we integrate its rightmost letter first.
For example, \(C_2(\gamma)=\int_\gamma ab\) integrates \(b\) up to
the moving point \(z\), then integrates the result against \(a\).
The inner integral equals \(\Li_1(z)-\Li_1(-1)\), where
\(\Li_1(z)=-\log(1-z)\). Hence
\[
 C_2(\gamma_m)=D_2-\Li_1(-1)\Delta_m,\qquad
 \tfrac34 C_2(\gamma_0)+\tfrac14 C_2(\gamma_1)=D_2 .
\]
The same two paths cancel the integral of \(a\). They leave
\[
 \tfrac34\int_{\gamma_0}aa+\tfrac14\int_{\gamma_1}aa
 =\tfrac34\,\frac{\Delta_0^2}{2}+\tfrac14\,\frac{\Delta_1^2}{2}
 =\frac{3T^2}{32}.
\]
Why can we leave this term in place? In Section~\ref{sec:quotient}
we keep words of length at most two. Appending \(b\) to \(a\) gives
\(ab\), but appending it to \(aa\) gives a word of length three,
which disappears. In general we need to cancel only the pure powers
of \(a\) of length less than \(k\).

\begin{lemma}\label{lem:winding}
For each \(k\ge1\) there is a rational linear combination \(\Gamma_k\)
of \(\gamma_0,\ldots,\gamma_{k-1}\) with coefficients summing to one such that
\[
 \int_{\Gamma_k}a^j=0\quad(1\le j<k),\qquad
 \int_{\Gamma_k} a^{k-1}b=D_k .
\]
\end{lemma}

\begin{proof}
Use the principal polylogarithms on the plane cut along \([1,\infty)\).
All the paths stay in this domain. Successive integration gives
\begin{equation}\label{eq:winding}
 C_k(\gamma_m):=\int_{\gamma_m}a^{k-1}b
   =\Li_k(i)-\sum_{j=1}^k \Li_j(-1)\frac{\Delta_m^{k-j}}{(k-j)!}.
\end{equation}
Indeed, replace the endpoint \(i\) by \(z\) and \(\Delta_m\) by the running
integral of \(a\). The right side vanishes at the starting point. Its
differential is \(b\) for \(k=1\), and for \(k>1\) it is the preceding
expression times \(a\).

In~\eqref{eq:winding}, \(C_k(\gamma_m)\) is a polynomial in \(m\)
of degree at most \(k-1\) whose value at \(m=1/4\) is \(D_k\).
For \(1\le j<k\) the polynomial
\(\int_{\gamma_m}a^j=\Delta_m^j/j!\) vanishes there.
Lagrange interpolation at \(1/4\) gives
\[
 \Gamma_k=\sum_{m=0}^{k-1}
 \left(\prod_{\substack{0\le h<k\\h\ne m}}\frac{1/4-h}{m-h}\right)\gamma_m .
\]
The coefficients sum to one by interpolation of the constant polynomial.
\end{proof}

Here \(\Gamma_1=\gamma_0\) and
\(\Gamma_2=\tfrac34\gamma_0+\tfrac14\gamma_1\).
These moment conditions require at least \(k\) distinct windings, since they
reproduce evaluation at \(1/4\) for every polynomial of degree below \(k\).
For fewer windings \(m\), the polynomial \(\prod_m(t-m)\) would have
degree below \(k\), vanish at every chosen winding and be nonzero at \(1/4\).

\newpage
\section{The two inputs for independence}\label{sec:inputs}

We recall what connects the integrals with algebraic independence.
From now on the curve is \(X=\A^1_F\setminus\{0,1\}\), with
\(F=\Q(i)\) and its indicated complex embedding. We use rational
mixed Tate motives over \(F\) in the sense of Deligne and
Goncharov~\cite[\S\S1--5]{DG}. We describe the required structures
to fix conventions.

A Tate line \(\Q(k)\) has comparison period \(T^k\) from Betti to
de Rham coordinates and Galois action by the \(k\)-th power of the
cyclotomic character at the prime two. Call \(k\) its Tate index.
A mixed Tate object has a filtration whose graded pieces are sums
of such lines. In the canonical graded rational fiber the motivic group
acts by a grading torus and a unipotent group \(U\) acting trivially
on each graded piece. A subspace stable under both defines a subobject.
The grading gives the de Rham splitting after extending scalars to \(F\).
A rational splitting on the Betti side can differ from it.
The discrepancy supplies the numbers \(D_k\).

\paragraph{1. Comparison at ordinary endpoints.}
We use the following results on the path from \(x=-1\) to \(y=i\).
The path homology truncated at length \(k\) is a mixed Tate object.
Its Betti vectors include the images of ordinary paths. In the graded
fiber the coordinates are indexed by words in \(a,b\) of length at most \(k\),
including the empty word \(1\). A word of length \(j\) has Tate index
\(j\). Under Betti to de Rham comparison a path has empty coordinate
one and the other coordinates are Chen's iterated integrals
\cite[\S\S3.11--3.13, 4, 5]{DG}. We use the same letters for forms
and the dual generators of the word algebra, with \(b=-d\log(1-z)\).

We need this object and its subquotients to have compatible Betti,
algebraic de Rham and arithmetic \(2\)-adic realizations in the sense of
\cite[\S8.1]{Mon}. At level four
Deligne~\cite[Corollary~4.12]{Del} used paths from a tangent at zero
to \(i\) to generate the mixed Tate category over \(\Z[i,1/2]\).
Here both endpoints lie in \(X(F)\). The advantage is
that Beilinson's construction gives the path cohomology as
\(H^k(X^k,B)\), with \(B\) the union of the faces
\[
 t_1=x,\quad t_2=t_1,\quad\ldots,\quad t_k=t_{k-1},\quad t_k=y .
\]
The faces have no common point since \(x\ne y\). Each proper subset imposes
independent equations, since at least one link in the chain is missing.
This gives a normal crossings divisor. To obtain a smooth variety,
write \(f_j\) for the \(k+1\) successive differences and impose
\(u_jv_j=f_j\) for each \(j\). The resulting smooth affine variety \(Z\)
realizes \(H^k(X^k,B)\) as a summand of \(H^{2k+1}(Z)(k+1)\).

Here we invoke Goel~\cite[Proposition~3.1 and Lemma~3.2]{Goel},
extending the construction in~\cite[Proposition~3.2 and Lemma~3.3]{Odd}.
The comparison on the diagram of faces before taking its total complex
uses~\cite[Lemma~3.1]{Odd}. The dual, path homology, is allowed too.
For a rank \(d\) object its dual is the tensor product of its
\((d-1)\)-st exterior power with the inverse determinant, and the
determinant here is Tate. The motivic subquotients below give
corresponding subquotients in the three realizations. We also use the
integral extension comparison of~\cite[Lemma~3.1]{Odd} and the
degree-one injectivity of~\cite[Lemma~4.3]{Goel} for Tate indices
\(k\ge2\) over \(F\). We describe the latter step in
Section~\ref{sec:dyadic}.

\paragraph{2. The period orbit bound.}
For such a compatibly presented system \(V\) over a number field,
let \(P_V\) be its comparison matrix in rational Betti and algebraic
de Rham bases. Let \(H\) be the Zariski closure of the arithmetic
\(2\)-adic Galois image on \(V\). We use OpenAI's bound
\cite[Theorem~7.3]{Mon}
\begin{equation}\label{eq:orbit}
  \trdeg_{\qb}\qb(P_V)\ \ge\ \dim H^\circ .
\end{equation}
Here \(H^\circ\) is the identity component and \(\qb(P_V)\) is generated
by the matrix entries. OpenAI's \href{https://github.com/openai/math/blob/main/lean/docs/382.md#scope}{published Lean Comparator statements}
of December~12 include the approximation theorem used in
Section~\ref{sec:mu}. The general period orbit bound~\eqref{eq:orbit} lies outside their scope.

\newpage
\section{Isolating one integral}\label{sec:quotient}

\begin{lemma}\label{lem:extension}
For each \(k\ge1\) the path homology has a subquotient
\[
 0\longrightarrow\Q(k)\longrightarrow E_k\longrightarrow\Q(0)
   \longrightarrow0
\]
with Betti to de Rham comparison matrix
\(\left(\begin{smallmatrix}1&0\\D_k&T^k\end{smallmatrix}\right)\).
\end{lemma}

\begin{proof}
We want to keep the empty word and \(a^{k-1}b\).
At \(k=2\) the list is \(1,a,b,aa,ab,ba,bb\). Since the action can
add an \(ab\)-component to \(a\), we first restrict to vectors with
zero \(a\)-coordinate. We will see that \(aa\) spans a stable line,
so we can then divide out the span of \(aa,b,ba,bb\).

Here is the action in all lengths. Use the unit tangent at zero
as an auxiliary basepoint and let \(p_z\) be the canonical graded
path from it to \(z\). In the truncated noncommutative word algebra
write a path from \(x\) to \(y\) as \(p_y w p_x^{-1}\), with composition
read from right to left. For \(u\in U\), write \(u(p_z)=p_zr_z\)
and let \(u_0\) act on the loops at the auxiliary basepoint. Thus
\begin{equation}\label{eq:action}
           w\longmapsto r_y u_0(w) r_x^{-1}.
\end{equation}
Let \(J\) be the two-sided ideal generated by \(b\). We claim
\[
 r_x,r_y\equiv1\pmod J,\qquad
 u_0(a)=a,\qquad u_0(b)\equiv b\pmod{J^2}.
\]
Filling in the puncture at \(1\) kills \(b\) and leaves the Kummer
path on \(\Gm\) for \(z\). Both endpoints are roots of unity, so
these Kummer classes vanish with rational coefficients. On \(\Gm\)
each \(r_z\) reduces to a group element \(\exp(ca)\), determined by its
degree-one Kummer coordinate \(c\). Thus \(c=0\) removes every positive
power of \(a\). This argument applies to a group element, whereas the
linear combinations in Lemma~\ref{lem:winding} require interpolation.
The loop at zero is fixed by \(U\). The loop generator at one is
conjugated by the change of the path to the tangent at one.
After filling in \(1\), that path has Kummer parameter \(1\),
so its change also equals \(1\) modulo \(J\).
Conjugating \(b\) therefore changes it by an element of \(J^2\).
These are the inertia and path formulas of Deligne and Goncharov
\cite[\S\S5.2--5.4, (5.11.1)--(5.11.5), Proposition~6.6]{DG},
applied to the punctures \(0,1\) and extended to \(F\).

In~\eqref{eq:action}, \(a^k\) is fixed by \(U\). Indeed, any nonconstant
term of either multiplier would give length greater than \(k\).
Thus \(\Q a^k\) is a Tate line and
\[
 W=\Q 1\oplus J\oplus\Q a^k
\]
is stable, since \(1\) maps into \(1+J\). On \(J/J^2\) the action of
\(U\) is trivial. Hence the span of all words in \(J\) except
\(a^{k-1}b\) is stable, as it contains \(J^2\). Divide \(W\) by this
span and by \(\Q a^k\). All these subspaces are graded. The surviving word
\(a^{k-1}b\) spans a subobject \(\Q(k)\) with quotient \(\Q(0)\).

Lemma~\ref{lem:winding} puts the comparison image of the rational Betti
vector \(\Gamma_k\) in \(W\otimes\C\), since the only excluded words
are \(a,\ldots,a^{k-1}\). Comparison respects the subobject, so the vector
lies in its Betti realization. Its image in the quotient has coordinates
\((1,D_k)\). The Tate generator for \(a^{k-1}b\) gives \((0,T^k)\),
with the sign fixed by our choice of \(b\).
\end{proof}

\section{Why each index contributes one dimension}\label{sec:dyadic}

\paragraph{The part that prevents splitting.}
If \(E_k\) split, a motivic section of \(\Q(0)\) would have graded
coordinate \((1,0)\). The rational Betti lift used in
Lemma~\ref{lem:extension} could differ from this section only by
a rational multiple of the Tate generator. Thus a splitting requires
\(D_k\in T^k\Q\).

At index one,
\[
 D_1=\log\frac{2}{1-i}=\tfrac12\log 2+\tfrac{\pi i}{4}.
\]
For \(k\ge2\), the odd terms of \(\Li_k(i)\) give \(i\beta(k)\)
and the even terms give \(2^{-k}\Li_k(-1)\). Hence
\begin{equation}\label{eq:parity}
 D_k=(1-2^{-k})(1-2^{1-k})\zeta(k)+i\beta(k).
\end{equation}
For even \(k\), \(T^k\Q\) is real and \(\beta(k)>0\) by the alternating
series. For odd \(k\), \(T^k\Q\) is imaginary and the real part of
\(D_k\) is positive, including at \(k=1\). Thus every extension is
nonsplit. Furthermore, Euler's evaluations of \(\zeta(2n)\) and
\(\beta(2n+1)\) show that the other component in~\eqref{eq:parity}
belongs to \(T^k\Q\). We shall use this last observation to count
the entries in the comparison field.

\paragraph{Passing to the prime two.}
Equation~\eqref{eq:orbit} concerns an arithmetic group. We therefore
need to know that the extensions remain nonsplit as \(2\)-adic Galois
representations. For \(k=1\) the form \(b=d\log(1/(1-z))\)
identifies the extension with the Kummer extension for
\((1-x)/(1-y)=1+i\). Its valuation at \(1+i\) in \(F=\Q(i)\) is one.
If the rational \(2\)-adic class were zero, some fixed power \(2^s\)
would kill the integral class. Kummer theory modulo \(2^h\)
would then make \((1+i)^{2^s}\) a \(2^h\)-th power in \(F\) for
every \(h\), impossible for \(h>s\).

For \(k\ge2\) we apply Goel's injectivity lemma~\cite[Lemma~4.3]{Goel}
with \(F(i)=F\). Here is why the integral comparison matters.
Clear denominators in the nonzero extension class to obtain an element
\(c\) of infinite order in \(M=H^1_{\rm mot}(F,\Z(k))\).
In this totally imaginary field \(M\) is finitely generated as in
the proof of that lemma, using the Friedlander--Suslin spectral
sequence~\cite[Theorem~13.6]{FS}. The coefficient sequence and the
Beilinson--Lichtenbaum comparison~\cite[Theorem~6.17]{V} give
\[
 M/2^h M\ \hookrightarrow\
 H^1_{\rm mot}(F,\Z/2^h(k))\ \simeq\ H^1(F,\Z/2^h(k)).
\]
By~\cite[Lemma~3.1]{Odd} the images of \(c\) under these maps are
the reductions of its integral realization. A rational splitting would, after clearing one
fixed denominator, put \(2^s c\) in \(2^hM\) for every \(h\).
Projection to the free part of \(M\) rules this out.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We specialize the density argument in~\cite[\S4]{Odd} and
\cite[\S4]{Goel} to a direct sum of extensions of distinct indices
(cf.~\cite[(A.13.1)]{DG}). Choose a finite set \(S\) of \(r\) positive
indices. Apply the period
orbit bound to
\[
                 V=\Q(1)\oplus\bigoplus_{k\in S} E_k .
\]
The first summand records the cyclotomic character \(t\). Its image is
infinite, so the algebraic group \(H\) projects onto \(\Gm\).
In bases respecting the extensions, the remaining blocks have the form
\[
             \begin{pmatrix}1&0\\v_k&t^k\end{pmatrix}.
\]
The kernel \(N\) of the projection is a closed subgroup of
\(\Ga^r\), hence a vector subspace in characteristic zero.
Conjugation by any lift of \(t\) multiplies coordinate \(k\) by \(t^k\).

This is where one extension per index suffices. The characters
\(t^k\) are distinct, so \(N\) is a sum of coordinate lines.
Indeed, take a \(t\) for which the eigenvalues are distinct and
interpolate in this diagonal operator to project onto each line.
If a coordinate were absent, \(H\) would act on the corresponding
extension through the torus alone. Representations of a split torus
are direct sums of character spaces. This would split that extension
at two, a contradiction. Thus \(\dim H^\circ=r+1\).

Set \(u_1=\log 2\), \(u_k=\beta(k)\) for even \(k\) and
\(u_k=\zeta(k)\) for odd \(k\ge3\).
Lemma~\ref{lem:extension} and~\eqref{eq:parity} give
\[
 \qb(P_V)=\qb(T,D_k:k\in S)=\qb(\pi,u_k:k\in S).
\]
By~\eqref{eq:orbit} its transcendence degree is at least \(r+1\).
There are just \(r+1\) generators on the right, proving the claim.
\end{proof}

\newpage
\section{Irrationality exponents}\label{sec:mu}

For irrational real \(\xi\), let \(\mu(\xi)\) be the supremum of \(w\)
such that \(|\xi-p/q|<q^{-w}\) for infinitely many rationals \(p/q\)
with \(q>0\). Litsey~\cite[Theorem~1.1]{Litsey} proved \(\mu(G)\le238.9791\).

\begin{theorem}\label{thm:mu}
Assume OpenAI's irrationality theorem for \(G\)~\cite[Theorem~1.1]{Cat}
and its approximation theorem for real curve periods~\cite{Approx}.
Then \(\mu(G)=2\).
\end{theorem}

\begin{proof}
Let \(\mathcal P\) be the field generated over \(\qb\) by iterated integrals
of regular forms on smooth affine curves over \(\qb\) along piecewise
\(C^1\) paths with algebraic endpoints. The approximation theorem gives
exponent two for every irrational real element of \(\mathcal P\).

On our curve both forms have the required shape \(f\,dg\), and the
paths of Section~\ref{sec:paths} qualify. Thus \(\int_{\gamma_0}a=-i\pi/2\)
and the two-path formula for \(D_2\) put \(\pi,D_2\) in \(\mathcal P\).
Hence \(G=(D_2-\pi^2/16)/i\) belongs to \(\mathcal P\) and is irrational
by hypothesis.
\end{proof}

For \(G/\zeta(3)\), Theorem~\ref{thm:main} rules out a rational relation between \(G\) and \(\zeta(3)\).

\begin{theorem}\label{thm:rational}
Assume the inputs of Theorem~\ref{thm:main} and the curve-period
approximation theorem~\cite{Approx}. Let \(\boldsymbol\xi\) be any finite
tuple of distinct entries in Theorem~\ref{thm:main}. For every nonconstant
rational function \(R\) in these variables with real algebraic coefficients,
\(R(\boldsymbol\xi)\) is defined and transcendental, and
\(\mu(R(\boldsymbol\xi))=2\).
\end{theorem}

\begin{proof}
Lemma~\ref{lem:winding} gives \(D_k\in\mathcal P\) for every \(k\).
The formula for \(D_1\) gives \(\log 2\). In~\eqref{eq:parity},
subtract the known multiple of \(T^k\) and divide by the remaining
nonzero algebraic factor. Thus every entry belongs to \(\mathcal P\).

Write \(R=A/B\). Theorem~\ref{thm:main} gives \(B(\boldsymbol\xi)\ne0\).
If the value were algebraic, say \(\alpha\), then \(A-\alpha B\)
would be a nonzero polynomial vanishing at \(\boldsymbol\xi\).
Hence the value is transcendental. It is real and lies in \(\mathcal P\),
so the approximation theorem applies.
\end{proof}

\begingroup
\small
\paragraph{Verification.}
An independent AI reviewer checked the mathematics and exposition of the December~13
draft using \(k+1\) paths and found no gap assuming the cited theorems. That review
predates the \(k\)-path simplification and Theorem~\ref{thm:rational}.

\endgroup
\end{document}